\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=2.4cm,vmargin=2.2cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array}
\usepackage{enumitem}
\setlist{itemsep=1pt,parsep=1pt,topsep=3pt}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\definecolor{cbblue}{RGB}{0,114,178}
\definecolor{cborange}{RGB}{213,94,0}
\title{Neutral drift: networks that lose their diversity\\ faster than the well-mixed population}
\author{Sebastian Senge\\Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A population of $N$ individuals lives on the vertices of a connected undirected graph, and all individuals have different types at the start. In each step a uniformly random individual reproduces, and its offspring replaces a uniformly random neighbour (birth-death updating). No type has an advantage. Let $T_N$ be the expected number of steps until only one type is left. The complete graph, which is the well-mixed population, has $T_N=(N-1)^2$, and the previous best lower bound for all graphs is of order $N\log N$.

For every $N\ge3$ we give a connected graph with $T_N\le C\,N(\log N)^3$ for an absolute constant $C$. So for large $N$ the complete graph is not the fastest graph, and the lower bound of order $N\log N$ is reached up to a factor of order $(\log N)^2$.

For every connected graph with least degree $d_{\min}$ and average degree $d_{\mathrm{av}}$ we prove $T_N\ge(d_{\min}/d_{\mathrm{av}})\,N^2/4$. So $T_N\ge N^2/4$ for regular graphs, $T_N\ge N^2/8$ for trees and $T_N\ge N^2/24$ for planar graphs, and a graph can be much faster than the complete graph only if its degrees are very uneven.

The fast graphs consist of about $\log_2N$ levels of doubling sizes. Followed back in time, all lines of descent soon pass through the single vertex at the top, where they merge.
\end{abstract}

\section{Introduction}

A finite population loses its diversity by chance alone. Even if no type has an advantage, some lines die out, and in the end all individuals descend from one ancestor. How long this takes depends on who can replace whom, that is, on the structure of the population. This paper is about the time until only one type is left, for populations on graphs.

\paragraph{Model.} There are $N\ge2$ individuals on the vertices of a connected undirected graph without loops or multiple edges, one on each vertex, and all have different types at the start. In each step a uniformly random vertex $u$ reproduces, and its offspring replaces the individual at a uniformly random neighbour of $u$. This is \emph{birth-death updating}, as in the Moran process on graphs, and no type has an advantage. Let $T_N$ be the expected number of steps until only one type is left. It measures how long the network keeps its diversity by chance alone \cite{brewster}.

\paragraph{Previous results.} The complete graph has $T_N=(N-1)^2$ \cite{brewster}. The general lower bound is $T_N=\Omega(N\log N)$ \cite{brewster}, and which graphs come close to it under birth-death updating is left open there. For the related question of the time that a single neutral mutant needs, some of the 112 connected graphs with six vertices are known to be faster than the complete graph \cite{gao}. The largest $T_N$ under birth-death updating has order $N^4$ \cite{brewster,schubr}, with an explicit upper bound for all graphs in \cite{loevseth}.

\paragraph{Results.}

\begin{theorem}[a network faster than the well-mixed population]\label{thm:fast}
There is an absolute constant $C$ such that for every $N\ge3$ some connected graph on $N$ vertices has, under birth-death updating,
\[ T_N\le C\,N(\log N)^3 . \]
\end{theorem}

Since the complete graph needs $(N-1)^2$ steps, it is not the fastest graph for large $N$. The graphs of Theorem \ref{thm:fast} come close to the lower bound $\Omega(N\log N)$, up to a factor of order $(\log N)^2$.

\begin{theorem}[when order $N^2$ is needed]\label{thm:lower}
Let $d_{\min}$ and $d_{\mathrm{av}}$ be the least and the average degree of a connected graph on $N\ge2$ vertices, and let $W$ be the sum of $1/d_v$ over all vertices $v$, where $d_v$ is the degree of $v$. Under birth-death updating
\[ T_N\ \ge\ \frac{N\,d_{\min}\,W}{4}\ \ge\ \frac{d_{\min}}{d_{\mathrm{av}}}\cdot\frac{N^2}{4} . \]
So $T_N\ge N^2/4$ for regular graphs, $T_N\ge N^2/8$ for trees and $T_N\ge N^2/24$ for planar graphs.
\end{theorem}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.5cm}>{\raggedright\arraybackslash}p{6.2cm}l@{}}
\toprule
 & previous best bounds \cite{brewster} & here\\
\midrule
least $T_N$ over all graphs on $N$ vertices & between $\Omega(N\log N)$ and $(N-1)^2$, the time of the complete graph & at most $C\,N(\log N)^3$\\
\addlinespace
lower bound for a given graph & $\Omega(N\log N)$ & $(d_{\min}/d_{\mathrm{av}})\cdot N^2/4$\\
\bottomrule
\end{tabular}
\caption{Birth-death updating on connected undirected graphs.}\label{tab:sum}
\end{table}

So a layered network can mix its lines of descent far better than a population in which everybody is a neighbour of everybody. It needs very uneven degrees: by Theorem \ref{thm:lower}, the ratio $d_{\mathrm{av}}/d_{\min}$ has to grow without bound if $T_N$ is of smaller order than $N^2$.

\paragraph{The fast network.} Put the vertices into levels of sizes $1,2,4,8,\dots$, where the last level takes the rest, and join two vertices when their levels are equal or next to each other (Figure \ref{fig:levels}). Ancestry explains the speed. Followed back in time, a line of descent moves between the levels almost like a symmetric random walk on about $\log_2N$ places, although the sizes of the levels grow exponentially. So all lines soon pass through the single vertex at the top, where they merge.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,v/.style={circle,draw=cbblue,fill=cbblue!20,thick,minimum size=3.6mm,inner sep=0pt}]
\coordinate(r) at (0,2.4);
\coordinate(p1) at (-1.1,1.2);\coordinate(p2) at (1.1,1.2);
\coordinate(q1) at (-2.4,0);\coordinate(q2) at (-0.8,0);\coordinate(q3) at (0.8,0);\coordinate(q4) at (2.4,0);
\draw[gray](r)--(p1)(r)--(p2)(p1)--(p2);
\foreach \i in {1,2}{\foreach \j in {1,...,4}{\draw[gray](p\i)--(q\j);}}
\draw[gray](q1)--(q2)--(q3)--(q4);
\draw[gray](q1)to[bend right=28](q3);\draw[gray](q2)to[bend right=28](q4);\draw[gray](q1)to[bend right=38](q4);
\foreach \n in {r,p1,p2,q1,q2,q3,q4}{\node[v] at (\n){};}
\node[font=\small,anchor=east] at (-3,2.4){$V_0$};\node[font=\small,anchor=east] at (-3,1.2){$V_1$};\node[font=\small,anchor=east] at (-3,0){$V_2$};
\begin{scope}[shift={(6.2,0)}]
\foreach \i/\y in {0/2.4,1/1.2,2/0}{\node[circle,draw,thick,minimum size=6mm,inner sep=0pt,font=\small](l\i) at (0,\y){\i};}
\foreach \i/\j in {0/1,1/2}{
\draw[->,thick,cborange](l\i)to[bend left=28]node[right,text=black,font=\small]{$a_{\j}$}(l\j);
\draw[->,thick,cborange](l\j)to[bend left=28]node[left,text=black,font=\small]{$a_{\i}$}(l\i);}
\end{scope}
\end{tikzpicture}
\caption{Left: the level network for $N=7$, with levels of sizes 1, 2 and 4. Right: the walk of a line of descent between the levels, with its jump rates in units of $N$ steps. Here $a_i$ is the size of level $i$ divided by the degree of its vertices, and it always lies between $2/15$ and $1$.}\label{fig:levels}
\end{figure}

Table \ref{tab:sim} shows simulated times. For $N=2^{20}-1$ a numerical upper bound gives $0.0162\cdot(N-1)^2$. For few vertices the level network is not faster: at $N=7$ it needs $47.6$ steps, against $36$ for the complete graph.

\begin{table}[ht]
\centering
\begin{tabular}{@{}cccc@{}}
\toprule
$N$ & runs & level network, $T_N/(N-1)^2$ & standard error\\
\midrule
127 & 60 & 1.01 & 0.06\\
255 & 12 & 0.84 & 0.08\\
511 & 12 & 0.45 & 0.04\\
\bottomrule
\end{tabular}
\caption{Simulated times of the level network as a multiple of the time $(N-1)^2$ of the complete graph.}\label{tab:sim}
\end{table}

\section{Lines of descent}\label{sec:lines}

\paragraph{Coalescing walks.} Let the steps happen at the points of a Poisson process of rate 1, independent of the choices made in the steps. The mean waiting time between two steps is 1, so the expected time until only one type is left is still $T_N$. For neighbours $u,v$ the events ``$u$ replaces $v$'' then form independent Poisson processes, one for each ordered pair, with rate $1/(N d_u)$.

Follow the ancestry of the individual at $v$ back in time. The line of descent jumps from $v$ to $u$ at every event ``$u$ replaces $v$''. Lines at different vertices use different events, so they move independently until they meet, and then they stay together. All individuals at time $t$ have one type exactly when all $N$ lines, followed back from time $t$ to time 0, have merged. Poisson processes on $[0,t]$ have the same law when time is reversed. So $T_N$ is the expected time in which $N$ coalescing random walks, one from each vertex, merge into one, where a walk at $v$ jumps to each neighbour $u$ at rate
\[ q(v,u)=\frac1{N d_u}. \]
This walk is reversible with weights $1/d_v$ and conductances $1/(N d_ud_v)$.

In both proofs we measure time in units of $N$ steps. Then the jump rates are $q(v,u)=1/d_u$, and
\begin{equation}\label{eq:tau}
T_N=N\,\EE\,\tau,
\end{equation}
where $\tau$ is the time in which all lines merge. The time until only one type is left has the same law in these units.

\paragraph{Commute times.} Consider a finite irreducible reversible chain on a set $V$ with weights $w$, jump rates $q$ and conductances $c(x,y)=w(x)q(x,y)$. The expected time from $x$ to $y$ plus the expected time from $y$ to $x$ is $w(V)R(x,y)$, where $w(V)$ is the sum of all weights and $R$ is the effective resistance. This is the classical commute time identity. The resistance $R(x,y)$ is at most the energy $\sum_ef(e)^2/c(e)$ of any unit flow $f$ from $x$ to $y$. For a flow along a path the energy is the sum of $1/c$ over its edges.

\section{Proof of Theorem \ref{thm:fast}}

\paragraph{The graph.} Let $N\ge3$, and let $L\ge1$ be the integer with $2^{L+1}-1\le N<2^{L+2}-1$. Take levels $V_0,\dots,V_L$ of sizes $n_i=2^i$ for $i<L$ and $n_L=N-(2^L-1)$, so that $2^L\le n_L<3\cdot2^L$. Two distinct vertices are adjacent when their levels differ by at most 1. This graph $G_N$ is connected, and $V_0$ is a single vertex, called 0. A vertex of level $i$ has degree
\[ d_i=n_{i-1}+n_i+n_{i+1}-1, \]
where absent levels count 0. (In this section an index $i$ of $d_i$ is a level.) Let $a_i=n_i/d_i$.

\begin{lemma}\label{lem:ai}
We have $2/15\le a_i\le1$ for all $i$.
\end{lemma}
\begin{proof}
For the upper bound, $a_0=1/n_1\le1$, and for $i\ge1$ we have $d_i\ge n_{i-1}+n_i-1\ge n_i$. For the lower bound, $d_i<n_{i-1}+n_i+n_{i+1}$. Always $n_{i-1}\le n_i/2$ for $i\ge1$, and $n_{i+1}<6n_i$ for $i<L$. Hence $d_i<7.5\,n_i$.
\end{proof}

A walk at level $i$ jumps to each vertex of level $i+1$ at rate $1/d_{i+1}$ and to each vertex of level $i-1$ at rate $1/d_{i-1}$. So its level is itself a Markov chain, a nearest-neighbour chain on $\{0,\dots,L\}$ with
\[ \text{rate}(i\to i+1)=a_{i+1},\qquad \text{rate}(i\to i-1)=a_{i-1}. \]
It is reversible with weights $a_i$ and conductances $a_ia_{i+1}\ge(2/15)^2$. So every level has a weight of constant order, and the level does a nearly symmetric walk on about $\log_2N$ sites.

\begin{lemma}\label{lem:hit}
From every vertex the expected time to hit vertex 0 is at most $H:=(15/2)^2L(L+1)$.
\end{lemma}
\begin{proof}
Hitting vertex 0 is the same as hitting level 0. In the level chain the total weight is at most $L+1$, and the resistance between two levels is at most $L(15/2)^2$. The commute time identity gives the claim.
\end{proof}

\begin{lemma}\label{lem:meet}
For any two starting vertices the expected meeting time of the two lines is at most
\[ M:=\Bigl(\frac{15}2\Bigr)^3(L+1)^2\bigl(8\ln(L+1)+100\bigr). \]
\end{lemma}
\begin{proof}
Let the two walks run independently for ever. When both are at level 0 they are at the same vertex, so they have met by then. The pair of levels is a product chain on the grid $\{0,\dots,L\}^2$. It is reversible with weights $a_ia_j$, whose sum is at most $(L+1)^2$, and conductances $a_ia_{i+1}a_j$ or $a_ia_ja_{j+1}$, which are all at least $(2/15)^3$. By the commute time identity it remains to show that in the grid with unit conductances
\[ R(p,o)\le8\ln(L+1)+100\qquad\text{for }o=(0,0)\text{ and each }p=(x,y). \]
Put $r=\lfloor L/2\rfloor$, so $r+1\ge(L+1)/2$. We build a unit flow from $p$ to $o$ in three kinds of steps. The row of a grid point is given by its second coordinate and the column by its first.

(a) \emph{Spreading.} There are signs $s,t\in\{1,-1\}$ such that $p+(si,tj)$ is in the grid for all $i,j\ge0$ with $i+j\le r$. Write $(i,j)$ for this point in this step. For $k=i+j<r$ send
\[ \frac{i+1}{(k+1)(k+2)}\ \text{ from }(i,j)\text{ to }(i+1,j),\qquad \frac{j+1}{(k+1)(k+2)}\ \text{ from }(i,j)\text{ to }(i,j+1). \]
If each point with $i+j=k$ receives $1/(k+1)$, then it sends out $(k+2)/((k+1)(k+2))=1/(k+1)$, and a point with $i+j=k+1$ receives $(i+j)/((k+1)(k+2))=1/(k+2)$. So this is a unit flow from $p$ to the uniform distribution on the $r+1$ points with $i+j=r$. The flows on the edges from layer $k$ to layer $k+1$ sum to 1, and each is at most $1/(k+2)$. So the energy is at most
\[ \sum_{k<r}\frac1{k+2}\le\ln(r+1). \]

(b) \emph{Rows.} These $r+1$ points lie in $r+1$ consecutive rows, one in each. Send the mass $1/(r+1)$ of each point along its row to column 0. The energy is at most $(r+1)L/(r+1)^2=L/(r+1)\le2$. The result is uniform on $\{0\}\times I_p$ with $I_p=\{c,\dots,c+r\}$ for some $c\ge0$.

(c) \emph{Joining.} Do (a) and (b) also for $o$ in the place of $p$, with $s=t=1$. This gives $I_o=\{0,\dots,r\}$. For each $j=0,\dots,r$ move mass $1/(r+1)$ from $(0,j)$ along row $j$ to $(j,j)$, then along column $j$ to $(j,c+j)$, and then along row $c+j$ to $(0,c+j)$. Each of these three stages uses $r+1$ disjoint paths of length at most $L$, so its energy is at most 2.

The sum of these 7 flows (two of kind (a), two of kind (b), three of kind (c), reversed where needed) is a unit flow from $p$ to $o$. The square root of the energy is a norm, so
\[ \sqrt{R(p,o)}\le2\sqrt{\ln(r+1)}+5\sqrt2 \qquad\text{and}\qquad R(p,o)\le8\ln(r+1)+100, \]
where the second bound uses $(\alpha+\beta)^2\le2\alpha^2+2\beta^2$. Since $r\le L$, this proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:fast}]
Let $m=\lceil\log_2N\rceil$ and $S=2Hm$. We follow the $N$ lines of $G_N$ in two phases.

\emph{Phase 1, of length $S$.} By Lemma \ref{lem:hit} and Markov's inequality, in each time block of length $2H$ a walk hits vertex 0 with probability at least $1/2$, whatever its position at the start of the block. So a given line has not visited vertex 0 by time $S$ with probability at most $2^{-m}\le1/N$.

Let $J$ be the number of events during $[0,S]$ that replace the individual at vertex 0. A line at vertex 0 jumps away exactly at these events. The number $J$ is Poisson distributed with mean $Sn_1/d_1=Sa_1\le S$. These events cut $[0,S]$ into $J+1$ intervals. Two lines that are at vertex 0 at some times in the same interval both stay there until the end of the interval, so they coalesce. Hence the number $K$ of distinct lines at time $S$ satisfies
\[ K\le(J+1)+\#\{v:\text{the line of $v$ has not visited 0 by time }S\},\qquad \EE K\le S+2 . \]

\emph{Phase 2.} Restart at time $S$ from the set $A$ of occupied vertices, $|A|=K$, and fix $x_0\in A$. If not all lines have coalesced after a further time $t$, then some $x\in A$ has a line that is different from that of $x_0$. By Lemma \ref{lem:meet} and Markov's inequality in blocks of length $2M$,
\[ \PP(\text{not all coalesced after a further time }t\mid A)\le\min\bigl(1,\,K\,2^{-\lfloor t/(2M)\rfloor}\bigr). \]
We integrate this over $t$. The first $\lceil\log_2K\rceil$ blocks contribute at most $2M$ each, and the later ones at most $2M(1+\frac12+\frac14+\cdots)=4M$ together. So the conditional expected remaining time is at most
\[ 2M\lceil\log_2K\rceil+4M\le2M(\log_2K+3). \]

\emph{Sum.} By Jensen's inequality for the logarithm,
\[ \EE\,\tau\le2Hm+2M\bigl(\log_2(S+2)+3\bigr). \]
Here $L+1\le\log_2(N+1)$, $H=O(L^2)$, $m\le L+2$, $M=O(L^2\log(L+1))$ and $S=O(L^3)$. So the first term is $O(L^3)$ and the second is $O(L^2\log^2(L+1))=O(L^3)$, for $L\ge1$ with absolute constants. By \eqref{eq:tau}, $T_N=N\,\EE\,\tau\le C\,N(\log N)^3$ for the graph $G_N$.
\end{proof}

Since $N(\log N)^3/(N-1)^2\to0$, the graph $G_N$ is faster than the complete graph for all large $N$.

\section{Proof of Theorem \ref{thm:lower}}

We measure time in units of $N$ steps, so that $u$ replaces a given neighbour $v$ at rate $1/d_u$. Put $w_v=1/(d_vW)$, so $\sum_vw_v=1$. Let $p_k(t)$ be the sum of $w_v$ over the vertices of type $k$ at time $t$, and let $F=\sum_kp_k^2$. At the start all types are different, so $F(0)=\sum_vw_v^2$. At the time $\tau$ at which only one type is left, $F(\tau)=1$.

\paragraph{The drift of $F$.} Consider an event ``$u$ replaces $v$'' where $u$ has type $l$ and $v$ has type $k\ne l$. It changes $F$ by
\[ (p_k-w_v)^2+(p_l+w_v)^2-p_k^2-p_l^2=2w_v(p_l-p_k)+2w_v^2 . \]
For $k=l$ nothing changes, and the first term on the right is 0 as well. The drift that comes from the first term is
\[ \frac2W\sum_{(u,v)}\frac{p_{\mathrm{type}(u)}-p_{\mathrm{type}(v)}}{d_ud_v}=0, \]
where the sum is over all ordered pairs of adjacent vertices, because the summand is antisymmetric. So the drift of $F$ is at most $2B$ with
\[ B=\sum_{(u,v)}\frac{w_v^2}{d_u} . \]
The chain is finite and $\EE\,\tau$ is finite, so Dynkin's formula gives
\begin{equation}\label{eq:dynkin}
1-\sum_vw_v^2\le2B\,\EE\,\tau .
\end{equation}

\paragraph{The bound on $B$.} We have $w_v^2=w_v/(d_vW)\le w_v/(d_{\min}W)$, and
\[ \sum_{(u,v)}\frac{w_v}{d_u}=\frac1W\sum_{(u,v)}\frac1{d_ud_v}\le\frac1W\sum_{(u,v)}\frac{d_u^{-2}+d_v^{-2}}2=\frac1W\sum_v\frac1{d_v}=1, \]
since each vertex $v$ is in $d_v$ ordered pairs at each of the two places. So $B\le1/(d_{\min}W)$, and with \eqref{eq:tau} and \eqref{eq:dynkin}
\[ T_N=N\,\EE\,\tau\ge\frac{N\,d_{\min}W}2\Bigl(1-\sum_vw_v^2\Bigr). \]

\paragraph{Conclusion.} We have $\sum_vw_v^2\le\max_vw_v\le1/2$. Indeed, the $N-1$ vertices other than $v$ have degree at most $N-1$ and contribute at least $(N-1)/(N-1)=1\ge1/d_v$ to $W$, so $1/d_v\le W/2$. This gives the first inequality of Theorem \ref{thm:lower}. The second one is $W\ge N/d_{\mathrm{av}}$, which is the inequality of the arithmetic and harmonic means.

Regular graphs have $d_{\min}=d_{\mathrm{av}}$. Trees have $d_{\min}=1$ and $d_{\mathrm{av}}<2$. Connected planar graphs have $d_{\min}\ge1$ and $d_{\mathrm{av}}<6$. This gives the three special cases. \qed

\section{Scope and open questions}

The proofs of both theorems are not formalized. The constant $C$ of Theorem \ref{thm:fast} is large, so the proof names no population size from which the level network is faster than the complete graph. The order of the least $T_N$ between $N\log N$ and $N(\log N)^3$ is open.

The results are about neutral types and birth-death updating. Under death-birth updating the star needs only $\Theta(N\log N)$ steps \cite{brewster}.

The folder \texttt{laif/neutral-drift-graphs} of the repository \url{https://github.com/ssenge/LAIF} contains a script that checks the level description of the fast network, tests Theorem \ref{thm:lower} on all connected graphs with 3 to 5 vertices, and produces the simulated times and the numerical upper bound of the introduction. The script uses floating point numbers, and no proof depends on it.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}